\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Tight Deterministic Communication Bounds for Asymmetric Vector XOR Composition},
  pdfauthor={Uladzislau Artsemyeu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\bits}{\{0,1\}}
\newcommand{\CC}{\operatorname{CC}}
\newcommand{\KW}{\operatorname{KW}}
\newcommand{\UR}{\mathsf{U}}
\newcommand{\Mux}{\operatorname{UrXorMux}}
\newcommand{\xor}{\oplus}
\setlist{itemsep=2pt,topsep=5pt}
\begin{document}
\begin{center}
{\LARGE\bfseries Tight Deterministic Communication Bounds for\\[4pt]
Asymmetric Vector XOR Composition\par}
\vspace{12pt}
{\large Uladzislau Artsemyeu}\\[3pt]
{\small Independent researcher}
\end{center}
\begin{abstract}
We determine the deterministic communication complexity of the asymmetric vector XOR composition $\UR_n \boxplus \KW_g$ of the universal relation with a vector-valued function $g:\bits^n\to\bits^n$, using the score $x \xor g(y)$ from revision~1 of Mihajlin and Smal (ECCC TR20-116, Definitions~29--30). We give an explicit deterministic bucket protocol that solves $\UR_n \boxplus \KW_g$ for every $n \ge 1$ and every public function $g$ using at most $n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 2$ bits of communication, including announcement of the output coordinate. For the multiplexor variant in which Alice and Bob hold private tables and must explicitly reject unequal tables or equal scores, two additional verification bits suffice, yielding at most $n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 4$ bits. This matches the $(3/2)n - O(\log n)$ lower bound of Mihajlin and Smal up to logarithmic additive terms and proves that the asymmetric formulation cannot yield a lower bound beyond $(3/2)n + O(\log n)$. We also record a machine-checked Lean~4 formalization in CSLib Frontier of both the new bucket upper bounds and the matching lower bound, including its transfer to the Boolean universal-relation composition $\UR_n \diamond \KW_G$. We make no claim regarding the symmetric formulation with score $g(x) \xor g(y)$ in the CCC~2021 and revision~2 versions of Mihajlin and Smal, or regarding the full KRW conjecture.
\end{abstract}

\section{Introduction}

The Karchmer--Wigderson (KW) equivalence~\cite{KW88,KW90} translates Boolean formula depth into deterministic communication complexity. In the Karchmer--Raz--Wigderson (KRW) program~\cite{KRW95}, one aims to prove that the communication complexity of composed search problems behaves roughly additively. A central intermediate step is to compose the universal relation $\UR_n$---in which Alice holds $x \in \bits^n$, Bob holds $y \in \bits^n$ with $x \neq y$, and they must output an index $i$ where $x_i \neq y_i$---with the KW game of an inner function. Gavinsky, Meir, Weinstein and Wigderson~\cite{GMWW17} proved a near-optimal lower bound for composing a function with the universal relation, and Meir~\cite{Meir17,Meir20,Meir23} developed further direct-sum and multiplexor results.

To make progress toward better depth lower bounds, Mihajlin and Smal~\cite{MS20r1,MS20r2,MS21} introduced the \emph{XOR-KRW} variant, in which the composed outputs are masked by bitwise XOR. Two subtly different definitions appear across the versions of their paper. In revision~1 of ECCC TR20-116 (Definitions~29 and~30)~\cite{MS20r1}, Alice receives $(x_A, y_A)$, Bob receives $(x_B, y_B)$, and the promise compares the \emph{asymmetric} masked vectors
\[
  x_A \xor g(y_A) \neq x_B \xor g(y_B),
\]
requiring the players to find a coordinate where either $x_A$ differs from $x_B$ or $y_A$ differs from $y_B$. By contrast, Definition~22 of the CCC~2021 proceedings version~\cite{MS21} and revision~2 of ECCC TR20-116~\cite{MS20r2} print the \emph{symmetric} score $g(x) \xor g(y)$.

In this note we prove that the asymmetric formulation with score $x \xor g(y)$ admits a deterministic protocol costing only $(3/2)n + O(\log n)$ bits---for \emph{every} function $g:\bits^n\to\bits^n$, whether public or held privately by each player. Together with the matching lower bound of Mihajlin and Smal, this determines the deterministic communication complexity of the asymmetric game up to logarithmic additive terms.

\subsection{Main Results}

Write $\CC(R)$ for the worst-case deterministic communication complexity of a search relation $R$ on all input pairs, counted as the depth of a binary protocol tree whose leaves output an answer (so announcing an element of a finite set $Z$ costs at most $\lceil \log_2 |Z| \rceil$ bits). Let $\UR_n \boxplus \KW_g$ denote the public-table asymmetric vector XOR composition (Definition~\ref{def:games}), and let $\Mux_n$ denote its private-table variant with explicit rejection (Definition~\ref{def:mux}).

\begin{theorem}[Main theorem]\label{thm:main}
The following deterministic communication bounds hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Public-table upper bound, new.)} For every integer $n \ge 1$ and every function $g : \bits^n \to \bits^n$,
\[
  \CC(\UR_n \boxplus \KW_g) \le n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 2.
\]
\item \textup{(Private-table upper bound, new.)} For every integer $n \ge 0$,
\[
  \CC(\Mux_n) \le n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 4.
\]
Here $\lceil \log_2(0) \rceil = 0$ by convention, matching the Lean definition \texttt{Nat.clog 2 0 = 0}.
\item \textup{(Matching transfer.)} For every $n \ge 1$ and every $g : \bits^n \to \bits^n$,
\[
  \CC(\UR_n \boxplus \KW_g) \le \CC(\Mux_n).
\]
\item \textup{(Matching lower bound, Mihajlin--Smal~\cite{MS21}, formalized.)} For every integer $n \ge 8$, there exists a function $g : \bits^n \to \bits^n$ such that
\[
  \CC(\UR_n \boxplus \KW_g) \ge n + \left\lfloor \frac{n - \lceil \log_2 n \rceil - 5}{2} \right\rfloor.
\]
Consequently, $\CC(\Mux_n)$ and the Boolean universal-relation composition $\UR_n \diamond \KW_{G}$ (for the scalar function $G$ of Definition~\ref{def:krw}) satisfy the same lower bound.
\end{enumerate}
\end{theorem}

The upper bounds~(i) and~(ii) and the transfer~(iii) are original contributions proved in Section~\ref{sec:upper}. The lower bound~(iv) is prior mathematics due to Mihajlin and Smal~\cite{MS21}, here formalized in Lean~4 using the dense-restriction accounting framework adapted from Chukhin, Kulikov, Mihajlin and Smal~\cite{CKMS26} (see Section~\ref{sec:lower}).

\paragraph{Why the protocol beats the trivial $2n + O(\log n)$ bound.}
Because Alice and Bob already know $g$ (when $g$ is public), they can trivially solve $\UR_n \boxplus \KW_g$ in $2n + \lceil \log_2(2n) \rceil$ bits by having Alice send $(x_A, y_A)$ in full. Our protocol saves $n/2 - O(\log n)$ bits by \emph{never} transmitting all of $y_A$ when the high halves match. Split each $n$-bit vector into $h = \lceil n/2 \rceil$ high bits and $l = \lfloor n/2 \rfloor$ low bits. Partition $\bits^n$ by the high bits of $g(y)$, and split each fiber into buckets of size at most $2^l$. Because every fiber contributes at most one partial bucket beyond its full buckets, the total number of buckets across all fibers is at most $2^{h+1}$. Alice sends a $(h+1)$-bit bucket identifier together with the $l$ low bits of her masked output $s_A = x_A \xor g(y_A)$, spending $n + 1$ bits. Bob checks whether this header matches his own in $1$ bit:
\begin{itemize}
\item If the headers \emph{match}, then $g(y_A)$ and $g(y_B)$ agree on their high bits, and $s_A, s_B$ agree on their low bits. Since $s_A \neq s_B$, the high bits of $s_A$ and $s_B$ must differ, so the high bits of $x_A$ and $x_B$ must differ. Alice sends those $h$ bits of $x_A$.
\item If the headers \emph{mismatch}, Alice sends her $l$-bit rank within the bucket. Since the bucket identifier plus rank determines $y_A$ injectively, Bob reconstructs $y_A$. If $y_A \neq y_B$, he outputs a differing coordinate of $(y_A, y_B)$; if $y_A = y_B$, then the mismatch must lie in the low bits of $(s_A, s_B)$, which equals a mismatch in the low bits of $(x_A, x_B)$.
\end{itemize}
Finally, Bob announces the chosen coordinate in $\lceil \log_2(2n) \rceil$ bits. Crucially, the bucket encoding exploits the \emph{asymmetry} between $x$ (which enters linearly as a mask) and $y$ (which enters only through $g(y)$).

\paragraph{Scope and non-claims.}
Theorem~\ref{thm:main} settles the leading constant $3/2$ for the asymmetric score $x \xor g(y)$ of~\cite[Defs.~29--30]{MS20r1}. It does \emph{not} apply to the symmetric score $g(x) \xor g(y)$ printed in~\cite[Def.~22]{MS21} and~\cite{MS20r2}, nor does it prove or refute the full KRW conjecture or separate $\mathsf{P}$ from $\mathsf{NC}^1$. The bucket protocol relies on arbitrary (nonuniform) preprocessing of the function $g$ to construct the bucket code; no claim is made about the computational efficiency of computing the code from a succinct description of $g$.

\section{Definitions and Game Variants}\label{sec:defs}

For $n \in \mathbb{N}$, identify $\bits^n$ with functions $\{0,\dots,n-1\} \to \bits$, and write $\xor$ for bitwise addition modulo~$2$. For $a, b \in \bits^n$ and $i \in \{0,\dots,n-1\}$, write $a_i \neq b_i$ for disagreement at coordinate~$i$. For $n = h + l$, write $\operatorname{hi}(v) \in \bits^h$ for the first $h$ bits of $v$ and $\operatorname{lo}(v) \in \bits^l$ for the last $l$ bits of $v$, so $v = (\operatorname{hi}(v), \operatorname{lo}(v))$. Note that both $\operatorname{hi}$ and $\operatorname{lo}$ commute with bitwise XOR:
\[
  \operatorname{hi}(u \xor v) = \operatorname{hi}(u) \xor \operatorname{hi}(v), \qquad
  \operatorname{lo}(u \xor v) = \operatorname{lo}(u) \xor \operatorname{lo}(v).
\]

\begin{definition}[Protocol depth and complexity]\label{def:prot}
A deterministic communication protocol $P$ over input sets $A, B$ with output set $Z$ is a finite binary decision tree. Each internal node is owned by either Alice (querying a Boolean predicate on $a \in A$) or Bob (querying a Boolean predicate on $b \in B$), and each leaf outputs an element $P(a,b) \in Z$. The \emph{depth} of $P$, denoted $\operatorname{depth}(P)$, is the maximum number of bits communicated on any root-to-leaf path. A protocol $P$ solves a search relation $R \subseteq A \times B \times Z$ on $X \times Y \subseteq A \times B$ if $(a,b,P(a,b)) \in R$ for all $(a,b) \in X \times Y$. The deterministic communication complexity $\CC_{X,Y}(R)$ is the minimum depth of a protocol solving $R$ on $X \times Y$ (and $\infty$ if none exists); we write $\CC(R) = \CC_{A,B}(R)$.
\end{definition}

Note that in Definition~\ref{def:prot}, if Alice holds an arbitrary message $f(a) \in M$ for a finite nonempty set $M$, she can transmit $f(a)$ completely in $\lceil \log_2 |M| \rceil$ bits (and similarly Bob can announce an output $z \in Z$ in $\lceil \log_2 |Z| \rceil$ bits).

\begin{definition}[Asymmetric vector XOR composition]\label{def:games}
Let $n \ge 1$ and $g : \bits^n \to \bits^n$. In the relation $\UR_n \boxplus \KW_g$ (formalized as \texttt{urXorFuncCompose}), Alice holds $a = (x_A, y_A) \in \bits^n \times \bits^n$, Bob holds $b = (x_B, y_B) \in \bits^n \times \bits^n$, and the valid outputs are elements of $Z_n = (\{0,\dots,n-1\} \times \{0\}) \cup (\{0,\dots,n-1\} \times \{1\})$ (representing the disjoint union $\mathrm{Fin}\,n \oplus \mathrm{Fin}\,n$). We write $a|_i$ for $(x_A)_j$ when $i = (j,0)$ and $(y_A)_j$ when $i = (j,1)$, and similarly for $b|_i$. A leaf $i \in Z_n$ is valid on $(a,b)$ if
\[
  x_A \xor g(y_A) \neq x_B \xor g(y_B) \implies a|_i \neq b|_i.
\]
On equal scores $x_A \xor g(y_A) = x_B \xor g(y_B)$, any output $i \in Z_n$ is accepted.
\end{definition}

\begin{definition}[Private-table multiplexor game with explicit rejection]\label{def:mux}
Let $n \in \mathbb{N}$. An input to $\Mux_n$ (formalized as \texttt{urXorMux}) is a triple $a = (x_A, y_A, g_A)$ where $x_A, y_A \in \bits^n$ and $g_A : \bits^n \to \bits^n$ is the player's private vector table. Define the \emph{score} $s(a) = x_A \xor g_A(y_A)$. The output set is $Z_n \cup \{\bot\}$, where $\bot$ denotes explicit rejection. Given Alice's input $a$ and Bob's input $b$:
\begin{itemize}
\item An output $i \in Z_n$ is valid if and only if $a|_i \neq b|_i$ (a returned coordinate must \emph{always} be genuine, even when $g_A \neq g_B$ or $s(a) = s(b)$).
\item Rejection $\bot$ is valid if and only if $g_A \neq g_B$ or $s(a) = s(b)$.
\end{itemize}
\end{definition}

\begin{lemma}[Transfer to private tables]\label{lem:mux-transfer}
For every $n \ge 1$ and every $g : \bits^n \to \bits^n$, $\CC(\UR_n \boxplus \KW_g) \le \CC(\Mux_n)$.
\end{lemma}
\begin{proof}
Let $P$ be any protocol solving $\Mux_n$. Define a protocol $Q$ for $\UR_n \boxplus \KW_g$ by embedding $(x,y) \mapsto (x,y,g)$ on both sides and replacing any leaf output $\bot$ by an arbitrary default coordinate (e.g., $(0,0) \in Z_n$). Clearly $\operatorname{depth}(Q) = \operatorname{depth}(P)$. Take any $(a,b)$ with $x_A \xor g(y_A) \neq x_B \xor g(y_B)$. On the embedded pair $((x_A,y_A,g), (x_B,y_B,g))$, the tables agree and the scores differ, so $P$ cannot output $\bot$; hence $P$ outputs a genuine index $i \in Z_n$ with $a|_i \neq b|_i$, and $Q$ returns the same $i$.
\end{proof}

We also recall the Boolean universal-relation composition used in Theorem~\ref{thm:main}(iv).

\begin{definition}[Boolean universal-relation composition]\label{def:krw}
For $m, n \in \mathbb{N}$ and a Boolean function $G : \bits^k \to \bits$, the relation $\UR_m \diamond \KW_G$ (formalized as \texttt{krwURFuncCompose}) gives Alice $X = (X_0,\dots,X_{m-1}) \in (\bits^k)^m$ and Bob $Y = (Y_0,\dots,Y_{m-1}) \in (\bits^k)^m$. Under the promise that $(G(X_0),\dots,G(X_{m-1})) \neq (G(Y_0),\dots,G(Y_{m-1}))$, they must output $(i, j)$ such that $(X_i)_j \neq (Y_i)_j$.

Given $n \ge 1$ and $g : \bits^n \to \bits^n$, set $k = 1 + \lceil \log_2 n \rceil + n$ and define the scalar function $G_g : \bits^k \to \bits$ (formalized as \texttt{urXorScalarFn}) on input $(b, \mathrm{idx}, w)$ by
\[
  G_g(b, \mathrm{idx}, w) = b \xor g(w)_{\mathrm{val}(\mathrm{idx}) \bmod n},
\]
where $\mathrm{val}(\mathrm{idx}) \in \{0,\dots,2^{\lceil \log_2 n \rceil}-1\}$ is the binary integer encoded by $\mathrm{idx}$.
\end{definition}

\begin{lemma}[Zero-overhead reduction to $\UR_n \diamond \KW_{G_g}$]\label{lem:krw-red}
For every $n \ge 1$ and every $g : \bits^n \to \bits^n$,
\[
  \CC(\UR_n \boxplus \KW_g) \le \CC(\UR_n \diamond \KW_{G_g}).
\]
\end{lemma}
\begin{proof}
Map Alice's input $(x,y)$ to $X_i = (x_i, \mathrm{enc}(i), y)$ for each $i \in \{0,\dots,n-1\}$, where $\mathrm{enc}(i)$ is the $\lceil \log_2 n \rceil$-bit binary encoding of $i$, and apply the same map to Bob's input. Then $G_g(X_i) = x_i \xor g(y)_i = (x \xor g(y))_i$ for every $i$, so the promise of $\UR_n \boxplus \KW_g$ implies the promise of $\UR_n \diamond \KW_{G_g}$. An answer $(i, j)$ with $(X_i)_j \neq (Y_i)_j$ cannot occur at the index-encoding positions (since $\mathrm{enc}(i)$ is identical on both sides); if $j = 0$ then $(x_A)_i \neq (x_B)_i$ so we output $(i,0) \in Z_n$, and if $j$ lies in the $w$-block at offset $r$ then $(y_A)_r \neq (y_B)_r$ so we output $(r,1) \in Z_n$. No extra bits are communicated.
\end{proof}

\section{The Bucket Protocol}\label{sec:upper}

We now prove the upper bounds of Theorem~\ref{thm:main}(i)--(ii). The core combinatorial ingredient is a fiber-splitting encoding that maps each $y \in \bits^{h+l}$ to a pair consisting of a $(h+1)$-bit bucket identifier and an $l$-bit rank inside its bucket, while ensuring every bucket lies entirely inside a single fiber of $\operatorname{hi} \circ g$.

\begin{lemma}[Bucket code]\label{lem:bucket}
For all $h, l \in \mathbb{N}$ and every function $f : \bits^{h+l} \to \bits^h$, there exists an injective map
\[
  c : \bits^{h+l} \to \bits^{h+1} \times \bits^l
\]
such that for all $y, z \in \bits^{h+l}$, if $c(y)_1 = c(z)_1$ then $f(y) = f(z)$.
\end{lemma}
\begin{proof}
For each $u \in \bits^h$, let $F_u = f^{-1}(u)$ and $m_u = |F_u|$. Since $\{F_u\}_{u \in \bits^h}$ partitions $\bits^{h+l}$, we have $\sum_{u \in \bits^h} m_u = 2^{h+l}$. Partition each fiber $F_u$ arbitrarily into $b_u = \lfloor m_u / 2^l \rfloor + 1$ buckets of size at most $2^l$, so there is an injection $e_u : F_u \hookrightarrow \{0,\dots,b_u - 1\} \times \bits^l$. Indeed, $m_u < (\lfloor m_u / 2^l \rfloor + 1) \cdot 2^l = b_u \cdot 2^l$, so $m_u \le b_u \cdot 2^l$.

Now count the total number of buckets across all fibers:
\[
  \sum_{u \in \bits^h} \lfloor m_u / 2^l \rfloor
  \le \frac{1}{2^l} \sum_{u \in \bits^h} m_u
  = \frac{2^{h+l}}{2^l}
  = 2^h.
\]
Therefore,
\[
  \sum_{u \in \bits^h} b_u
  = \sum_{u \in \bits^h} \lfloor m_u / 2^l \rfloor + |\bits^h|
  \le 2^h + 2^h
  = 2^{h+1}.
\]
Hence there exists an injection $\iota : \bigsqcup_{u \in \bits^h} \{0,\dots,b_u-1\} \hookrightarrow \bits^{h+1}$. Define $c(y) = (\iota(f(y), \beta), \rho)$ where $e_{f(y)}(y) = (\beta, \rho)$.

If $c(y)_1 = c(z)_1$, injectivity of $\iota$ implies both $f(y) = f(z)$ and that $y, z$ receive the same bucket index $\beta$ inside $F_{f(y)}$. If moreover $c(y)_2 = c(z)_2$, then $e_{f(y)}(y) = e_{f(y)}(z)$, so injectivity of $e_{f(y)}$ yields $y = z$. Thus $c$ is injective and its first component determines $f(y)$.
\end{proof}

Notice that the bound $2^{h+1}$ holds for \emph{every} fiber profile $(m_u)$---no matter how skewed the distribution of $\operatorname{hi}(g(y))$ is---because each fiber wastes at most one partially filled bucket.

For each $g : \bits^{h+l} \to \bits^{h+l}$, apply Lemma~\ref{lem:bucket} to $f_g(y) = \operatorname{hi}(g(y))$ to obtain a bucket code $c_g : \bits^{h+l} \to \bits^{h+1} \times \bits^l$. Define Alice's header on input $a = (x_A, y_A, g_A)$ to be
\[
  H(a) = \bigl(c_{g_A}(y_A)_1,\, \operatorname{lo}(s(a))\bigr) \in \bits^{h+1} \times \bits^l.
\]
We next show that a short follow-up message from Alice always enables Bob to find a differing coordinate whenever $g_A = g_B$ and $s(a) \neq s(b)$.

\begin{lemma}[Matching-header reply]\label{lem:high-reply}
Suppose $h \ge 1$ and $u \in \bits^h$. Given Bob's input $b = (x_B, y_B, g_B)$, there exists an index $i(u,b) \in Z_{h+l}$ such that for every input $a = (x_A, y_A, g_A)$ satisfying
\[
  g_A = g_B, \qquad s(a) \neq s(b), \qquad H(a) = H(b), \qquad \operatorname{hi}(x_A) = u,
\]
we have $a|_{i(u,b)} \neq b|_{i(u,b)}$.
\end{lemma}
\begin{proof}
We claim that $u \neq \operatorname{hi}(x_B)$ whenever such an input $a$ exists. Indeed, suppose for contradiction that $u = \operatorname{hi}(x_B)$. From $H(a) = H(b)$ and $g_A = g_B$ we obtain $c_{g_B}(y_A)_1 = c_{g_B}(y_B)_1$ and $\operatorname{lo}(s(a)) = \operatorname{lo}(s(b))$. By Lemma~\ref{lem:bucket}, the first equality forces $\operatorname{hi}(g_B(y_A)) = \operatorname{hi}(g_B(y_B))$. Combined with $\operatorname{hi}(x_A) = u = \operatorname{hi}(x_B)$, this yields
\[
  \operatorname{hi}(s(a))
  = \operatorname{hi}(x_A) \xor \operatorname{hi}(g_B(y_A))
  = \operatorname{hi}(x_B) \xor \operatorname{hi}(g_B(y_B))
  = \operatorname{hi}(s(b)).
\]
Since $\operatorname{lo}(s(a)) = \operatorname{lo}(s(b))$ as well, we obtain $s(a) = s(b)$, contradicting $s(a) \neq s(b)$.

Therefore, if $u \neq \operatorname{hi}(x_B)$, Bob chooses any high coordinate $j < h$ with $u_j \neq (\operatorname{hi}(x_B))_j$ and sets $i(u,b) = (j,0) \in Z_{h+l}$; then any valid $a$ satisfies $(x_A)_j = u_j \neq (x_B)_j$. If $u = \operatorname{hi}(x_B)$, no such $a$ exists, and Bob may output the default index $(0,0) \in Z_{h+l}$ (which exists since $h \ge 1$).
\end{proof}

\begin{lemma}[Mismatching-header reply]\label{lem:rank-reply}
Suppose $h \ge 1$, $\mathrm{msg} \in \bits^{h+1} \times \bits^l$, and $v \in \bits^l$. Given Bob's input $b = (x_B, y_B, g_B)$, there exists an index $i'(\mathrm{msg}, v, b) \in Z_{h+l}$ such that if $\mathrm{msg} \neq H(b)$, then every input $a = (x_A, y_A, g_A)$ satisfying
\[
  g_A = g_B, \qquad H(a) = \mathrm{msg}, \qquad c_{g_A}(y_A)_2 = v
\]
satisfies $a|_{i'(\mathrm{msg},v,b)} \neq b|_{i'(\mathrm{msg},v,b)}$.
\end{lemma}
\begin{proof}
Since $c_{g_B}$ is injective, there is at most one $y^* \in \bits^{h+l}$ with $c_{g_B}(y^*) = (\mathrm{msg}_1, v)$. Choose any $y^*$ satisfying this equation if one exists (and let $y^*$ be arbitrary otherwise). Whenever an input $a$ satisfies $g_A = g_B$, $H(a) = \mathrm{msg}$, and $c_{g_A}(y_A)_2 = v$, we have $c_{g_B}(y_A) = (\mathrm{msg}_1, v)$, so injectivity of $c_{g_B}$ forces $y_A = y^*$.

We consider two cases:
\begin{itemize}
\item If $y^* \neq y_B$, Bob picks a coordinate $j \in \{0,\dots,h+l-1\}$ with $y^*_j \neq (y_B)_j$ and outputs $(j,1) \in Z_{h+l}$. Every matching $a$ has $y_A = y^*$, so $(y_A)_j \neq (y_B)_j$.
\item If $y^* = y_B$ and $\mathrm{msg} \neq H(b)$, then we must have $\mathrm{msg}_2 \neq \operatorname{lo}(s(b))$. Indeed, if $\mathrm{msg}_2 = \operatorname{lo}(s(b))$, then for any matching $a$ we have $y_A = y^* = y_B$ and $g_A = g_B$, whence $\mathrm{msg}_1 = c_{g_A}(y_A)_1 = c_{g_B}(y_B)_1 = H(b)_1$, giving $\mathrm{msg} = H(b)$, a contradiction. (If no matching $a$ exists, Bob outputs the default index $(0,1) \in Z_{h+l}$.) Otherwise, pick a low coordinate $j < l$ where $(\mathrm{msg}_2)_j \neq \operatorname{lo}(s(b))_j$, and set $i'(\mathrm{msg},v,b) = (h+j, 0) \in Z_{h+l}$. For every matching $a$, since $g_A = g_B$ and $y_A = y_B$, we have $g_A(y_A)_{h+j} = g_B(y_B)_{h+j}$, while
\[
  (x_A)_{h+j} \xor g_A(y_A)_{h+j}
  = \operatorname{lo}(s(a))_j
  = (\mathrm{msg}_2)_j
  \neq \operatorname{lo}(s(b))_j
  = (x_B)_{h+j} \xor g_B(y_B)_{h+j}.
\]
Canceling the common bit yields $(x_A)_{h+j} \neq (x_B)_{h+j}$. \qedhere
\end{itemize}
\end{proof}

We now assemble the common proposal protocol and deduce both upper bounds.

\begin{proposition}[Common proposal protocol]\label{prop:proposal}
For every $n \ge 1$, there exists a deterministic protocol $P$ on $\Mux_n$ inputs with output set $Z_n$ such that
\[
  \operatorname{depth}(P) \le n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 2
\]
and for all input pairs $(a,b)$ with $g_A = g_B$ and $s(a) \neq s(b)$, we have $a|_{P(a,b)} \neq b|_{P(a,b)}$.
\end{proposition}
\begin{proof}
Set $h = \lceil n/2 \rceil = \lfloor (n+1)/2 \rfloor$ and $l = \lfloor n/2 \rfloor$, so $n = h + l$, $h \ge 1$, and $l \le h$. The protocol proceeds in four stages:
\begin{enumerate}[label=\textup{\arabic*.}]
\item Alice transmits $\mathrm{msg} = H(a) \in \bits^{h+1} \times \bits^l$. Cost: $(h+1) + l = n + 1$ bits.
\item Bob sends one bit indicating whether $\mathrm{msg} = H(b)$. Cost: $1$ bit.
\item If $\mathrm{msg} = H(b)$, Alice sends $u = \operatorname{hi}(x_A) \in \bits^h$ (cost $h$ bits) and Bob announces $i(u,b) \in Z_n$ from Lemma~\ref{lem:high-reply} (cost $\lceil \log_2(2n) \rceil$ bits). If $\mathrm{msg} \neq H(b)$, Alice sends $v = c_{g_A}(y_A)_2 \in \bits^l$ (cost $l \le h$ bits) and Bob announces $i'(\mathrm{msg},v,b) \in Z_n$ from Lemma~\ref{lem:rank-reply} (cost $\lceil \log_2(2n) \rceil$ bits).
\end{enumerate}
The total worst-case depth is at most
\[
  (n + 1) + 1 + \max(h, l) + \lceil \log_2(2n) \rceil
  = n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 2.
\]
Correctness whenever $g_A = g_B$ and $s(a) \neq s(b)$ follows directly from Lemma~\ref{lem:high-reply} in the matching case and Lemma~\ref{lem:rank-reply} in the mismatching case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)--(ii)]
For~(i), fix any public table $g : \bits^n \to \bits^n$ and run the protocol $P$ of Proposition~\ref{prop:proposal} on inputs $(x_A, y_A, g)$ and $(x_B, y_B, g)$. Whenever $x_A \xor g(y_A) \neq x_B \xor g(y_B)$, the tables agree and the scores differ, so $P$ returns a valid differing coordinate in $Z_n$; on equal scores any output is valid.

For~(ii), if $n = 0$ the single-leaf protocol outputting $\bot$ has depth $0$ and is valid because the only two scores are equal. For $n \ge 1$, compose $P$ with a $2$-bit verification stage: after $P$ returns a candidate index $i \in Z_n$, Alice sends $a|_i$ (1 bit) and Bob sends $b|_i$ (1 bit). If $a|_i \neq b|_i$, they output $i$; otherwise they output $\bot$. The total depth is at most $\operatorname{depth}(P) + 2 \le n + \lceil n/2 \rceil + \lceil \log_2(2n) \rceil + 4$. If the protocol outputs $i \in Z_n$, the verification ensures $a|_i \neq b|_i$ unconditionally (even when $g_A \neq g_B$). If the protocol outputs $\bot$, then $a|_{P(a,b)} = b|_{P(a,b)}$, so by the contrapositive of Proposition~\ref{prop:proposal} we must have $g_A \neq g_B$ or $s(a) = s(b)$, making rejection valid.
\end{proof}

\section{Matching Lower Bound}\label{sec:lower}

For completeness, we summarize the matching lower bound of Theorem~\ref{thm:main}(iv), which is prior mathematics due to Mihajlin and Smal~\cite{MS21} and formalized in CSLib Frontier contribution~\#16743~\cite{Frontier16743} using the dense-restriction accounting framework adapted from Chukhin, Kulikov, Mihajlin and Smal~\cite{CKMS26}.

\begin{proposition}[Dense-restriction lower bound, {\cite{MS21,CKMS26,Frontier16743}}]\label{prop:dense}
For all integers $n, d \in \mathbb{N}$ satisfying $2d + \lceil \log_2 n \rceil + 5 \le n$, there exists a function $g : \bits^n \to \bits^n$ such that for every subset $X \subseteq \bits^n \times \bits^n$ with $|X| \ge 2^{n+1}$ (i.e., density at least $2^{-(n-1)}$ in $\bits^n \times \bits^n$),
\[
  \CC_{X,X}(\UR_n \boxplus \KW_g) \ge d + 1.
\]
\end{proposition}

In the formalized proof (\texttt{UrXorLowerBound.lean}), each depth-$\le d$ protocol solving $\UR_n \boxplus \KW_g$ on $X \times X$ extracts a compact predictor skeleton specifying at most $2^d$ leaves, each determining one coordinate of $g(y)$ or separating inputs via a coordinate of $x$ or $y$. For a fixed skeleton, the number of inputs $z = (x,y) \in \bits^n \times \bits^n$ whose function value $g(y)$ is successfully predicted by the skeleton is bounded via a Chernoff tail estimate over a uniformly random $g : \bits^n \to \bits^n$. Taking a union bound over all skeletons shows that when $2d + \lceil \log_2 n \rceil + 5 \le n$, strictly fewer than $2^{n \cdot 2^n}$ functions $g$ admit a skeleton achieving $2^{n+1}$ hits, establishing the existence of a hard $g$.

\begin{proof}[Derivation of Theorem~\ref{thm:main}(iii)--(iv)]
Part~(iii) is Lemma~\ref{lem:mux-transfer}. For~(iv), let $n \ge 8$ and set $d = \lfloor (n - \lceil \log_2 n \rceil - 5)/2 \rfloor$. An elementary induction shows $\lceil \log_2 n \rceil + 5 \le n$ for all $n \ge 8$ (at $n = 8$, $3 + 5 = 8$, and increasing $n$ by $1$ grows $2^{n-5}$ by a factor of $2$ while $n$ grows by $1$). Thus $2d + \lceil \log_2 n \rceil + 5 \le n$, so Proposition~\ref{prop:dense} supplies a function $g : \bits^n \to \bits^n$ defeating every depth-$\le d$ protocol on every square $X \times X$ of density at least $2^{-(n-1)}$.

By the diagonal walk (\texttt{Protocol.le\_ecomplexity\_of\_dense}, following~\cite{CKMS26}), starting from the full domain $Z_0 = \bits^n \times \bits^n$ of size $2^{2n} = 2^{n-1} \cdot 2^{n+1}$, at each step we follow the protocol on the diagonal pairs $(z,z)$ for $z \in Z_i$, passing to the child corresponding to whichever bit value is sent by at least half of $Z_i$. The resulting subset $Z_{i+1} \subseteq Z_i$ satisfies $|Z_{i+1}| \ge |Z_i|/2$, and the child subprotocol solves $\UR_n \boxplus \KW_g$ on $Z_{i+1} \times Z_{i+1}$. If a protocol had depth at most $(n - 1) + d$, then either it terminates early at some leaf solving a square of size at least $2^{n+1}$ (with remaining depth $0 \le d$), or after $n - 1$ steps we obtain a square $X \times X$ with $|X| \ge 2^{n+1}$ solved by a subprotocol of depth at most $d$, contradicting Proposition~\ref{prop:dense}. Hence
\[
  \CC(\UR_n \boxplus \KW_g) \ge (n - 1) + (d + 1) = n + d = n + \left\lfloor \frac{n - \lceil \log_2 n \rceil - 5}{2} \right\rfloor.
\]
The same lower bound transfers immediately to $\Mux_n$ by Lemma~\ref{lem:mux-transfer} and to $\UR_n \diamond \KW_{G_g}$ by Lemma~\ref{lem:krw-red}. At the boundary $n = 16$, this gives $\CC(\UR_{16} \boxplus \KW_g) \ge 19$ for some $g$, while Theorem~\ref{thm:main}(i) gives $\CC(\UR_{16} \boxplus \KW_g) \le 16 + 8 + 5 + 2 = 31$ for every $g$.
\end{proof}

Combining parts~(i)--(iv) of Theorem~\ref{thm:main}, we obtain for all $n \ge 8$:
\[
  \frac{3}{2}n - \frac{1}{2}\lceil \log_2 n \rceil - 3
  \le \max_{g : \bits^n \to \bits^n} \CC(\UR_n \boxplus \KW_g)
  \le \CC(\Mux_n)
  \le \frac{3}{2}n + \lceil \log_2 n \rceil + 6.
\]
Thus the gap between the upper and lower bounds is at most $\frac{3}{2}\lceil \log_2 n \rceil + 9$ bits.

\section{Lean 4 Formalization and Scope}\label{sec:lean}

All parts of Theorem~\ref{thm:main}, together with Lemmas~\ref{lem:mux-transfer} and~\ref{lem:krw-red} and Proposition~\ref{prop:dense}, are formally verified in Lean~4 within CSLib Frontier~\cite{CSLib,Mathlib} in two merged contributions:
\begin{itemize}\raggedright
\item \textbf{Contribution \#16743} (lower bound, commit \href{https://github.com/cslib-community/cslib-frontier/commit/73ab09d8e5caec37bb0dc95a0e15cf4141961ba1}{\texttt{73ab09d8e5ca}})~\cite{Frontier16743}: module \texttt{UrXorLowerBound.lean} proves
\texttt{exists\_\allowbreak urXor\allowbreak Func\allowbreak Compose\_\allowbreak dense\_\allowbreak ecomplexity\_\allowbreak ge},
\texttt{exists\_\allowbreak urXor\allowbreak Func\allowbreak Compose\_\allowbreak ecomplexity\_\allowbreak ge}, and
\texttt{exists\_\allowbreak krwUR\allowbreak Func\allowbreak Compose\_\allowbreak ecomplexity\_\allowbreak ge},
plus the non-vacuity witness at $n = 16$.
\item \textbf{Contribution \#16762} (upper bounds and transfer, commit \href{https://github.com/cslib-community/cslib-frontier/commit/d013caeb3ce452bed1a554358933c6c46cac2e66}{\texttt{d013caeb3ce4}})~\cite{Frontier16762}: module \texttt{UrXorUpperBound.lean} proves
\texttt{ecomplexity\_\allowbreak urXor\allowbreak Func\allowbreak Compose\_\allowbreak le},
\texttt{ecomplexity\_\allowbreak urXor\allowbreak Mux\_\allowbreak le}, and
\texttt{ecomplexity\_\allowbreak urXor\allowbreak Func\allowbreak Compose\_\allowbreak le\_\allowbreak urXor\allowbreak Mux}.
\end{itemize}
{\raggedright Both modules live under \texttt{CslibFrontier/\allowbreak Computability/\allowbreak Communication/\allowbreak Multiplexor\allowbreak HalfDuplex\allowbreak XORKRW/} and use only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The ancillary file \texttt{Check.lean} restates all six main theorems and checks directly against the pinned merge commit \texttt{d013caeb3ce4}.\par}

\paragraph{Acknowledgments and tool use.}
The Lean formalization builds on CSLib Frontier, including Christian Reitwiessner's dense-restriction diagonal walk (\texttt{DenseRestriction.lean}), as well as CSLib~\cite{CSLib} and Mathlib~\cite{Mathlib}. The lower bound formalizes the theorem of Mihajlin and Smal~\cite{MS21} using the dense-restriction method of Chukhin, Kulikov, Mihajlin and Smal~\cite{CKMS26}. OpenAI Codex and Google Antigravity were used to assist in developing the bucket protocol proof, writing and verifying the Lean formalizations, checking bibliographic metadata, and drafting and editing this manuscript. No AI system is listed as an author; the human author takes responsibility for the content of the paper.

\end{document}